\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,booktabs,xcolor}
\usepackage{bookmark}
\definecolor{ink}{HTML}{194660}
\definecolor{teal}{HTML}{086053}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
 pdftitle={No effective separation of tractable and NP-hard finite promise CSPs},
 pdfauthor={Xuyang Peng}}
\input glyphtounicode
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\A}{\mathbf A}
\newcommand{\B}{\mathbf B}
\newcommand{\X}{\mathbf X}
\newcommand{\Y}{\mathbf Y}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathsf P}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\zero}{\mathbf 0}
\newcommand{\one}{\mathbf 1}
\newcommand{\noto}{\nrightarrow}
\DeclareMathOperator{\PCSP}{PCSP}
\DeclareMathOperator{\CSP}{CSP}
\DeclareMathOperator{\Pol}{Pol}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{No effective separation of tractable and\\ NP-hard finite promise CSPs}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We construct a fixed relational structure $\A$ on 25 elements and a
polynomial-time map from nonempty finite Wang tile sets $T$ to finite
structures $\B_T$ with
$\A\to\B_T$. If $T$ tiles the plane, basic linear programming solves the
decision problem $\PCSP(\A,\B_T)$. Otherwise the problem is NP-hard.
Thus, if $\PP\ne\NP$, no algorithm distinguishes tractability from
NP-hardness even on templates promised to fall into one of these classes.
We associate an additive preorder to each polymorphism. Sufficiently
many disjoint sets dominating a greatest singleton force a tiling of a
prescribed finite square. A forbidden square yields bounded nonempty
lists of coordinates. Under each variable substitution the image of the
list is contained in the list of the resulting minor. We also prove
unconditional undecidability results for
$(d,r)$-homomorphisms, local consistency reductions and the Sherali--Adams
hierarchy.
\end{abstract}

\section{Introduction}

Given the relation tables of a finite structure $\A$, one can determine
which side of the finite CSP dichotomy theorem applies to it.
For example, one can exhaustively test for a six-ary Siggers polymorphism.
Its presence gives a polynomial-time algorithm and its absence gives
NP-completeness \cite{BBKO,Bul,Zhu}. What happens to this classification
problem if the input also specifies how much the constraints may be relaxed?

A finite promise template consists of two finite structures $\A,\B$ of the
same finite relational signature with $\A\to\B$, where arrows denote
homomorphisms. The decision problem $\PCSP(\A,\B)$ takes a finite structure
$\X$ of that signature and must
\[
   \text{accept if }\X\to\A,\qquad
   \text{reject if }\X\noto\B .
\]
Either answer is allowed otherwise. We call $\A$ the strong structure and
$\B$ the weak structure. Tractability means that a deterministic
polynomial-time algorithm meets these requirements. Hardness is under
polynomial-time many-one reductions taking yes and no instances to the
respective promised sides. We write $\CSP(\A)=\PCSP(\A,\A)$.

The question of a dichotomy for finite promise CSPs was discussed by
Barto, Bul\'in, Krokhin and Opr\v sal \cite[\S\S1, 11]{BBKO}.
We ask about the effectiveness of a classification. Given a template promised to define either a
tractable or an NP-hard problem, can we tell which case holds?

\begin{theorem}\label{thm:main}
There is a fixed structure $\A$ on 25 elements in a signature with seven
relations of arity at most six, and a polynomial-time construction taking a
nonempty finite Wang tile set $T$ to a structure $\B_T$ on $12|T|$ elements,
such that $\A\to\B_T$ and the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $T$ tiles $\Z^2$, basic linear programming \textup{(BLP)} solves
$\PCSP(\A,\B_T)$.
\item If $T$ does not tile $\Z^2$, then $\PCSP(\A,\B_T)$ is NP-hard.
\end{enumerate}
\end{theorem}

We use the plane domino problem in Berger's theorem
\cite{ABB,Berger}. Tiles have fixed orientation, and there is no prescribed
tile at the origin. Write $H,V\subseteq T^2$ for the allowed ordered pairs
of horizontal and vertical neighbours, respectively. Thus a tiling assigns a
tile to each point such that a step in the positive first coordinate respects
$H$ and a step in the positive second coordinate respects $V$.
If every finite square admits a tiling, we may centre successively larger
odd squares at the origin and extract a subsequence stabilizing on each
finite square. Its limit tiles the plane. Hence failure to tile can be
recognized by enumerating square sizes and trying all assignments.
By Berger's undecidability theorem, the tile sets that tile the plane
are therefore not computably enumerable. Excluding the empty set preserves
both statements.

\begin{corollary}\label{cor:separation}
Even with $\A$ fixed as in Theorem~\ref{thm:main}, no computably enumerable
set of templates contains all tractable templates and excludes every
NP-hard template. If $\PP\ne\NP$, tractability is not computably enumerable
and NP-hardness is not co-computably enumerable. Under this assumption the
two cases are undecidable even with a promise that one of them holds.
\end{corollary}

\begin{proof}
The inverse image of such a set under the computable map
$T\mapsto(\A,\B_T)$ would be computably enumerable. By
Theorem~\ref{thm:main} it consists of exactly the tile sets that tile the
plane. When $\PP\ne\NP$, the two classes of templates are disjoint,
so both the tractable templates and the complement of the NP-hard templates would serve as
separators if computably enumerable. A classifier required to halt only
on the promised templates would still halt on every output of the
construction.
\end{proof}

Theorem~\ref{thm:main} is unconditional. If $\PP=\NP$, all these decision
problems are tractable by testing $\X\to\A$, so the complexity classes of
templates overlap. The structural properties proved below remain disjoint
in that case. The existence of an intermediate finite promise CSP remains
a separate question.

\paragraph{Prior work and the obstruction.}
Larrauri \cite[Theorems 3.1--3.3]{Lar} proved that the classes of finite
templates solved by BLP, affine integer programming and their combination
are each undecidable. For BLP even a two-element strong domain suffices.
His BLP construction interprets the grid using rational weights of the
form $2^{-i}3^{-j}$ \cite[\S9.2.2]{Lar}. This exploits the exact arithmetic
of the relaxation. A template on which BLP fails could still admit
another polynomial-time decision algorithm. Hardness of finding a solution
to the weak constraints on accepted instances also leaves the complexity
of decision open.

To reach NP-hardness we need to control arbitrary polymorphisms.
An $m$-ary polymorphism is a homomorphism $f\colon\A^m\to\B$, where powers
carry the relations coordinatewise. Its minor along a map $\pi\colon[m]\to[n]$
is
\[
 f^\pi(x_1,\ldots,x_n)=f(x_{\pi(1)},\ldots,x_{\pi(m)}),
 \qquad [m]=\{1,\ldots,m\}.
\]
We use positive arities. The family of polymorphisms with these minor
operations is the minion $\Pol(\A,\B)$. By \cite[Theorem 7.9]{BBKO}, BLP
works exactly when this family contains fully symmetric functions in all
arities. At the other end, the small-set criterion of
\cite[Corollary 5.13]{BBKO} gives NP-hardness if one can assign to each $f$
a bounded list $J(f)$ of coordinates such that $\pi(J(f))$ meets $J(f^\pi)$
for every $\pi$. We obtain the stronger property
\begin{equation}\label{eq:lists}
  1\le |J(f)|\le d,\qquad \pi(J(f))\subseteq J(f^\pi)
\end{equation}
with $d$ depending only on the template. A symmetric function of arity
greater than $d$ precludes this property, since every permutation would
preserve its nonempty list.

\paragraph{Proof idea.}
The strong structure lets us ask how a polymorphism compares two vectors
with entries in $\{0,\ldots,4\}$. Its answers give a total preorder
compatible with addition whenever the sums stay in this box. For the BLP
algorithm the comparison is simply by averages. For arbitrary
polymorphisms we work directly in the preorder.

Consider a greatest singleton $S$ in the induced order on subsets of the
coordinates. If many disjoint sets are at least as large as $S$, we can
repeatedly pass from a set $U$ to a set between $2U$ and $4U$ in the
preorder. An exact doubling may be unavailable. We therefore encode
one grid step by a sequence of such moves, using a phase modulo four
to tell when the step is complete. The same phase governs an entire
row or column. This produces a large tiled square. When a square is
forbidden, we select each coordinate whose singleton admits few disjoint
sets above it. This definition gives~\eqref{eq:lists} by taking inverse
images.

Section~\ref{sec:template} gives the tables and the BLP algorithm.
Section~\ref{sec:order} extracts the lists. In Section~\ref{sec:hard}
we use the inclusion in~\eqref{eq:lists} to give a direct hardness proof
via the local consistency reduction of Dalmau and Opr\v sal \cite{DO}.
Section~\ref{sec:consequences} answers two questions from
\cite[\S10, Other Meta-Problems]{Lar} about recognizing reductions and
gives the corresponding obstruction for Sherali--Adams relaxations.

\section{The template and the BLP algorithm}\label{sec:template}

Put $D=\{0,1,2,3,4\}$. The two universes are
\[
  A=D^2,\qquad B_T=\{-1,0,1\}\times\{0,1,2,3\}\times T .
\]
Write $[a,b]$ for an element of $A$ and $c,p,t$ for the sign, phase and
tile projections on $B_T$. In specifying a weak tuple we use subscripts
for its positions, so $c_i$ is the sign at position $i$. All components
left unspecified are unrestricted.

\subsection{Comparison relations}

Table~\ref{tab:comparison} gives the first five relations. All parameters
and sums displayed as entries of strong elements must belong to $D$.
The last two rows use the same rule $F$ on three signs. When both inputs
are nonpositive, the third sign must be nonpositive and must be negative
if either input is negative. In symbols,
\[
 F(c_1,c_2,c_3)\quad\Longleftrightarrow\quad
 \bigl[(c_1\le 0\ \text{and}\ c_2\le 0)\ \Longrightarrow\
 c_3\le\min\{c_1,c_2\}\bigr].
\]
\begin{table}[ht]
\centering
\caption{The five relations that govern comparisons.}\label{tab:comparison}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
Relation & Strong tuples & Weak condition\\
\midrule
Order & $[a,b]$ with $a\le b$ & $c_1\le 0$\\
Unit & $[1,0]$ & $c_1=1$\\
Reversal & $([a,b],[b,a])$ & $c_2=-c_1$\\
Transitivity & $([a,b],[b,e],[a,e])$ & $F(c_1,c_2,c_3)$\\
Addition & $([a,b],[a',b'],[a+a',b+b'])$ & $F(c_1,c_2,c_3)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Two relations for moving on the grid}

The phase records a dyadic scale modulo four. We want to compare a
positive quantity $u$ with a new quantity $w$ in $[2u,4u)$. Their dyadic
scales differ by one or two. A decrease in the phase then signals exactly
one crossing between consecutive blocks of four scales.

For $a,b,v\in\{0,1\}$ the strong tuples are given below. Each relation
contains all eight choices of the parameters.
\begin{align*}
 R_{\mathrm h}^\A:\quad &([a,0],[b,0],[2a,b],[b,4a],[a,v],[b,v]),\\
 R_{\mathrm v}^\A:\quad &([a,0],[b,0],[2a,b],[b,4a],[v,a],[v,b]).
\end{align*}
For $\alpha\in\{\mathrm h,\mathrm v\}$ let $E_{\mathrm h}=H$ and
$E_{\mathrm v}=V$. A tuple in $B_T^6$ belongs to $R_\alpha^{\B_T}$
automatically unless
\begin{equation}\label{eq:trigger}
       c_1=1,\qquad c_3\le 0,\qquad c_4=-1 .
\end{equation}
When all three tests hold, membership requires
\begin{equation}\label{eq:move}
 (p_2-p_1)\bmod 4\in\{1,2\},\qquad
 \begin{cases}
    t_5=t_6 &\text{if }p_2>p_1,\\
    (t_5,t_6)\in E_\alpha &\text{if }p_2<p_1 .
 \end{cases}
\end{equation}
Here and below residues are least nonnegative. The phase is read in
positions 1 and 2, which do not involve the other coordinate $v$.
The tiles are read in positions 5 and 6, which involve both coordinates.

These seven tables are computable in polynomial time by enumerating
tuples of arity at most six. Fix $t_0\in T$. The map
\[
       [a,b]\longmapsto(\sgn(a-b),0,t_0)
\]
preserves the comparison relations. On a strong tuple of either grid
relation, \eqref{eq:trigger} would require $a>0$ and $2a\le b$ for bits
$a,b$, which is impossible. Thus the map witnesses $\A\to\B_T$.

\subsection{Rounding distributions using a tiling}\label{sec:round}

For $x>0$ define integers $\ell(x),k(x),\varphi(x)$ by
\[
  \ell(x)=\lfloor\log_2 x\rfloor=4k(x)+\varphi(x),
  \qquad 0\le \varphi(x)<4 .
\]
In particular $k(x)$ can be negative. Set $k(0)=\varphi(0)=0$.
Suppose $\theta\colon\Z^2\to T$ is a tiling. For a probability
distribution $\mu$ on $A$, let $x,y$ be the means of the two entries of
$[a,b]$ under $\mu$. Define
\begin{equation}\label{eq:round}
 \Phi(\mu)=\bigl(\sgn(x-y),\,\varphi(x),\,\theta(k(x),k(y))\bigr).
\end{equation}

\begin{lemma}\label{lem:round}
If $\mu_1,\ldots,\mu_h$ are position marginals of a distribution supported
on $R^\A$, then $(\Phi(\mu_1),\ldots,\Phi(\mu_h))\in R^{\B_T}$.
\end{lemma}

\begin{proof}
Taking expectations in a common distribution preserves the equalities
and inequalities in Table~\ref{tab:comparison}. For transitivity, the
difference of the two entries at the third position is the sum of the
differences at the first two. The same identity holds for addition.
Their expected differences therefore obey the sign rule $F$.

For a grid relation, let $u,w,z$ be the means of the parameters $a,b,v$.
The first four pairs of means are
\[
     [u,0],\quad [w,0],\quad [2u,w],\quad [w,4u].
\]
If~\eqref{eq:trigger} holds, then $u>0$ and $2u\le w<4u$. Hence
$\ell(w)-\ell(u)\in\{1,2\}$. If $\varphi(w)>\varphi(u)$ then $k(w)=k(u)$,
and if $\varphi(w)<\varphi(u)$ then $k(w)=k(u)+1$.
For the horizontal relation the last two tiles are
$\theta(k(u),k(z))$ and $\theta(k(w),k(z))$. They agree in the first
case and form an $H$-pair in the second. For the vertical relation
the fixed argument $k(z)$ comes first, giving equality or a $V$-pair.
This proves~\eqref{eq:move}.
\end{proof}

BLP asks for one distribution on $A$ per variable of $\X$ and one
distribution on $R^\A$ per constraint in $R^\X$. At every position
the marginal must equal the distribution of the variable there.
These conditions form a polynomial-size rational linear program.
Point masses give feasibility whenever $\X\to\A$. Conversely, applying
$\Phi$ to the variable distributions of a feasible solution gives
$\X\to\B_T$ by Lemma~\ref{lem:round}. The decision algorithm only tests
feasibility. The tiling enters solely in the soundness proof.

Applying $\Phi$ to the empirical distribution of $m$ arguments also gives
a fully symmetric polymorphism of every positive arity $m$. Indeed, for
each coordinatewise relation the $m$ strong tuples give a common
empirical distribution as in Lemma~\ref{lem:round}.

\section{Extracting a square or a bounded list}\label{sec:order}

Fix a polymorphism $f\colon\A^m\to\B_T$. For $u,v\in D^m$
write $f[u,v]=f([u_1,v_1],\ldots,[u_m,v_m])$ and define
\[
 u\preceq_f v\ \Longleftrightarrow\ c(f[u,v])\le 0,\qquad
 u\prec_f v\ \Longleftrightarrow\ c(f[u,v])=-1.
\]
We suppress the subscript for a fixed $f$.

\begin{lemma}\label{lem:preorder}
The relation $\preceq$ is a total preorder with strict part $\prec$.
It respects coordinatewise order and satisfies $\zero\prec\one$.
Whenever $u\preceq v$, $u'\preceq v'$ and both sums lie in $D^m$, we have
\[
                 u+u'\preceq v+v',
\]
strictly if either comparison is strict.
\end{lemma}

\begin{proof}
Reversal makes the two signs obtained by swapping $u$ and $v$ opposite.
In particular the diagonal sign is zero, at least one orientation has
nonpositive sign, and a negative sign is equivalent to strict comparison.
The transitivity row applied coordinatewise gives transitivity. Order
gives monotonicity, and Unit with Reversal gives $\zero\prec\one$.
The addition row gives the final assertion, including strictness.
\end{proof}

We identify a subset of $[m]$ with its indicator vector. Thus $aU$ for
$a\in D$ is a multiple of that vector, while a sum of disjoint sets is
their union. At least one singleton is strictly above $\zero$. Otherwise
adding the comparisons of the singletons with $\zero$ would give
$\one\preceq\zero$. Choose a greatest singleton $S_0$, breaking ties arbitrarily.

\subsection{Building a sequence of scales}

\begin{lemma}\label{lem:chain}
If $4^L$ pairwise disjoint sets are each $\succeq S_0$, there are
subsets $S_1,\ldots,S_L$ of $[m]$ such that
\begin{equation}\label{eq:chain}
        2S_i\preceq S_{i+1}\prec 4S_i\qquad(0\le i<L).
\end{equation}
\end{lemma}

\begin{proof}
At step $i$ maintain $S_i\succeq S_0$ and a family of $4^{L-i}$
disjoint sets each $\succeq S_i$. If $i<L$, any four of them have
union $\succeq 4S_i$, so $\one\succeq 4S_i$.

Scan the coordinates in their natural order and stop at the first prefix
$P$ with $2S_i\preceq P$. Such a prefix exists and is nonempty.
Writing $P=P'\cup\{j\}$ for its last step, we have
$P'\prec 2S_i$ by totality and $\{j\}\preceq S_0\preceq S_i$. Hence
\[
       2S_i\preceq P=P'+\{j\}\prec 3S_i\preceq 4S_i.
\]
Take $S_{i+1}=P$. Since $S_i\preceq 2S_i$, the new set is still
$\succeq S_0$. Grouping the old family into fours and taking unions
produces the next family. Every partial sum in this argument has entries
at most four.
\end{proof}

\subsection{Reading a square}

\begin{lemma}\label{lem:square}
A sequence as in Lemma~\ref{lem:chain} yields a tiling by $T$ of a square of
side at least $1+\lfloor L/4\rfloor$.
\end{lemma}

\begin{proof}
For $0\le i,j\le L$ set
\[
         p_i=p(f[S_i,\zero]),\qquad \tau_{ij}=t(f[S_i,S_j]).
\]
Use the bits of $S_i,S_{i+1},S_j$ for the parameters $a,b,v$ in $R_{\mathrm h}^\A$,
one coordinate at a time. The outputs in the first four positions are
\[
    f[S_i,\zero],\quad f[S_{i+1},\zero],\quad
    f[2S_i,S_{i+1}],\quad f[S_{i+1},4S_i].
\]
Positivity of $S_i$ and~\eqref{eq:chain} give precisely
\eqref{eq:trigger}. The same four outputs occur for $R_{\mathrm v}^\A$. In particular
$\delta_i=(p_{i+1}-p_i)\bmod 4$ belongs to $\{1,2\}$. For every $j$,
the last two outputs in the two relations give
\[
\begin{array}{lll}
 p_{i+1}>p_i: & \tau_{ij}=\tau_{i+1,j}, &
                   \tau_{ji}=\tau_{j,i+1},\\[2pt]
 p_{i+1}<p_i: & (\tau_{ij},\tau_{i+1,j})\in H, &
                   (\tau_{ji},\tau_{j,i+1})\in V.
\end{array}
\]
In particular all entries along a given boundary obey the same case,
even where the two axes use overlapping subsets of $[m]$.

Cut the index interval $\{0,\ldots,L\}$ between $i$ and $i+1$ at each
decrease of phase. If there are $q$ cuts, then
\[
  p_L=p_0+\sum_{i=0}^{L-1}\delta_i-4q,\qquad
  q=\left\lfloor\frac{p_0+\sum_{i=0}^{L-1}\delta_i}{4}\right\rfloor
       \ge\lfloor L/4\rfloor .
\]
Use the resulting $q+1$ intervals on both axes. The equalities make
$\tau$ constant on each rectangle formed by two intervals. Assign this
common value to the corresponding cell of a $(q+1)\times(q+1)$ square.
At any cut, the last index on the left and the first on the right witness
the required adjacency of the two cells in the compressed array.
\end{proof}

\subsection{Choosing coordinates}

\begin{proposition}\label{prop:lists}
If $T$ admits no tiling of an $s\times s$ square, then
$\Pol(\A,\B_T)$ satisfies~\eqref{eq:lists} with $d=4^{4s}-1$.
\end{proposition}

\begin{proof}
Set $C=4^{4s}$. Given $f$ of arity $m$, put $j\in J(f)$ precisely when
there is no family $U_1,\ldots,U_C\subseteq[m]$ with
\[
    U_a\cap U_b=\varnothing\quad(a\ne b),\qquad
    U_a\succeq_f\{j\}\quad(1\le a\le C).
\]
We allow repeated empty sets. In particular a singleton equivalent
to $\zero$ is never selected.

The index of $S_0$ belongs to $J(f)$, since otherwise
Lemmas~\ref{lem:chain} and~\ref{lem:square} with $L=4s$ would give a
square containing the forbidden square. If $C$ indices were selected,
their singletons would themselves witness nonselection of a least
of those singletons. Thus $1\le |J(f)|<C$.

For $\pi\colon[m]\to[n]$ and $U,W\subseteq[n]$ we have
\[
 f^\pi[U,W]=f[\pi^{-1}U,\pi^{-1}W].
\]
Suppose $\pi(j)$ is unselected for $f^\pi$. Pull back a witnessing
family under $\pi$. The inverse images remain pairwise disjoint,
including any that become empty, and each satisfies
\[
     \pi^{-1}U_a\succeq_f \pi^{-1}\{\pi(j)\}\succeq_f\{j\}.
\]
The last comparison is coordinatewise. Hence $j$ is unselected for $f$.
Taking the contrapositive proves the inclusion in~\eqref{eq:lists}.
\end{proof}

\section{Hardness by a local consistency reduction}\label{sec:hard}

At this point the small-set criterion \cite[Corollary 5.13]{BBKO}
already gives NP-hardness. We give a direct proof that also identifies
a specific reduction used in Section~\ref{sec:consequences}.
Throughout the rest of the paper let $\Q$ be the Boolean structure
with one symbol for each nonempty Boolean relation of arity one through
four, interpreted by that relation. In particular $\CSP(\Q)$ contains
all signed clauses of 3-SAT and is NP-complete.

\subsection{Bounded lists of partial solutions}

A partial solution on $U$ is an assignment satisfying every constraint
whose variables all lie in $U$. Barto and Kozik's combinatorial gap theorem
\cite[Theorem 1]{BK} uses bounded lists at two sizes and requires only
one compatible pair for each inclusion. Here every restriction of a
listed assignment is listed, which permits an elementary induction.

\begin{lemma}\label{lem:local}
Put $k_1=4$ and $k_d=4(k_{d-1}+1)$ for $d\ge2$.
Suppose an instance of $\CSP(\Q)$ has, for every set $U$ of at most
$k_d$ variables, a nonempty set $L_U$ of at most $d$ partial solutions
on $U$. Suppose also that
\[
     h\in L_U,\ W\subseteq U\quad\Longrightarrow\quad h|_W\in L_W .
\]
Then the instance has a solution.
\end{lemma}

\begin{proof}
For $d=1$, read the unique value at each singleton. On the scope of
each constraint these values agree with the unique listed assignment.

Let $d\ge2$. Say that a set $U$ forces a value for $x\in U$ if every
member of $L_U$ assigns that value to $x$. Suppose first that each
$x$ has a forcing set $U_x$ of size at most $k_{d-1}+1$. Choose one
such set for each variable and give $x$ its forced value. For any
constraint the union of the chosen sets for its variables has size
at most $4(k_{d-1}+1)$. Every listed assignment on that union realizes
all the chosen values on the constraint, so they satisfy it.

Otherwise some $x$ takes both Boolean values on the list of every
set containing $x$ of size at most $k_{d-1}+1$. For $|U|\le k_{d-1}$
form the new list
\[
   L'_U=\{h|_U:h\in L_{U\cup\{x\}},\ h(x)=0\}.
\]
It is nonempty and has size at most $d-1$ because at least one assignment
with $h(x)=1$ was discarded. Restricting first to $W\cup\{x\}$ shows
that these lists still satisfy the restriction condition. Induction
completes the proof.
\end{proof}

\subsection{The reduction}

We recall the $k$-consistency reduction of Dalmau and Opr\v sal
\cite[Definition 3.10]{DO} from $\CSP(\Q)$ to $\PCSP(\A,\B_T)$.
For an input $\X$ and each $U\subseteq X$ of size at most $k$, start
with the set $\mathcal F_U$ of all partial solutions on $U$. For every
$W\subseteq U$, remove assignments on $U$ whose restriction is missing
on $W$, and assignments on $W$ having no extension on $U$. Iterate
until stable. Write
$\rho_{UW}\colon\mathcal F_U\to\mathcal F_W$ for restriction on the
remaining sets.

Take a disjoint copy of $\A^{\mathcal F_U}$ for each $U$. For
$W\subseteq U$ and $a\colon\mathcal F_W\to A$, identify
\begin{equation}\label{eq:identify}
      (W,a)\ \sim\ (U,a\circ\rho_{UW}).
\end{equation}
The output $\Y$ has the resulting equivalence classes as elements and
the images of all relation tuples from all copies as its relations.
The construction takes polynomial time for fixed $k$. Indeed, there
are $O((1+|X|)^k)$ sets and each power has size at most $25^{2^k}$.

\begin{proposition}\label{prop:reduction}
If~\eqref{eq:lists} holds, the $k_d$-consistency reduction takes
$\X\to\Q$ to $\Y\to\A$ and $\X\noto\Q$ to $\Y\noto\B_T$.
\end{proposition}

\begin{proof}
The restrictions of a solution $h$ survive every deletion. Evaluating
each $a$ at $h|_U$ gives a projection of the corresponding power to
$\A$, and these projections agree under~\eqref{eq:identify}.

Conversely suppose that $\Y\to\B_T$. Every $\mathcal F_U$ is nonempty.
Indeed a power with empty index set is a singleton satisfying both
unary relations, whose weak counterparts are disjoint.
Composing each copy's quotient map with the homomorphism gives a
polymorphism $f_U$ with arguments indexed by $\mathcal F_U$. Fix an
enumeration of each index set. Equation~\eqref{eq:identify} gives
\[
       f_W=f_U^{\rho_{UW}},\qquad
       \rho_{UW}(J(f_U))\subseteq J(f_W).
\]
Each selected argument is itself a partial solution. Thus
$L_U=J(f_U)$ meets all the hypotheses of Lemma~\ref{lem:local},
giving $\X\to\Q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:template} proves the size bounds, the homomorphism
and part (i). If there is no plane tiling, choose a forbidden square
of side $s$ by compactness. Propositions~\ref{prop:lists}
and~\ref{prop:reduction} give part (ii). The integers $s,d,k_d$
are constants for the reduction to a fixed hard template. The algorithm
constructing $\B_T$ uses only the tile set and the two adjacency relations.
\end{proof}

\section{Undecidability of reduction and relaxation criteria}\label{sec:consequences}

Larrauri \cite[\S10]{Lar} asks whether one can recognize the existence
of a $(d,r)$-homomorphism for some parameters, and whether one can
recognize reducibility by $k$-consistency for some $k$. The two questions
have opposite directions of mapping. In the notation below the Boolean
problem is the source of the reduction and its polymorphisms are the
target of the homomorphism.

\begin{theorem}\label{thm:criteria}
For the fixed $\A$ and $\Q$ above, each of the following properties of a
finite $\B$ with $\A\to\B$ is undecidable.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{itm:dr} There is a $(d,r)$-homomorphism
$\Pol(\A,\B)\to\Pol(\Q,\Q)$ for some positive integers $d,r$.
\item\label{itm:cons} For some $k\ge1$ the $k$-consistency reduction
from $\CSP(\Q)$ to $\PCSP(\A,\B)$ is correct.
\item\label{itm:sa} Some level of the Sherali--Adams hierarchy solves
$\PCSP(\A,\B)$. The same undecidability holds for each fixed level
$\ell\ge6$ in the convention below.
\end{enumerate}
On $\B_T$, \ref{itm:dr} and \ref{itm:cons} hold exactly when $T$ fails
to tile, and \ref{itm:sa} holds exactly when $T$ tiles.
\end{theorem}

Dalmau and Opr\v sal \cite[Corollaries C.6 and 3.13]{DO} give
the implication from \ref{itm:dr} to \ref{itm:cons}. In their notation
one first maps $\omega(M)$ to $M=\Pol(\A,\B)$ by extending each operation
to the ambient argument set with dummy arguments. This map commutes with
minors, so one can compose it with the given $(d,r)$-homomorphism.
Their characterization of Sherali--Adams by reductions to linear
programming, together with composition of reductions, gives closure of
solvability at some level under consistency reductions
\cite[Theorems 3.7 and 4.3, Corollary 3.13]{DO}. Barto, Hadek and Zhuk give minion
characterizations of solvability at some level of Sherali--Adams and
of the saturated-power version of the $k$-consistency reduction
\cite[Corollary 6.13 and Theorem 6.14]{BHZ}.

Here we prove undecidability by making the same tile set control all
three properties. We give the distribution argument explicitly to track
the levels and to rule out each proposed reduction on the tiling side
by an unsatisfiable input whose image maps to $\B_T$.

\subsection{Chains of minors}

A $(d,r)$-homomorphism in the sense of Barto and Kozik
\cite[Definition 3]{BK} assigns to each $f$ a nonempty set $\xi(f)$ of at most
$d$ target operations of the same arity. For each chain
$f_0,\ldots,f_r$ with $f_{i+1}=f_i^{\pi_i}$, there must be $i<j$ and
$g\in\xi(f_i)$ such that
$g^{\pi_{j-1}\circ\cdots\circ\pi_i}\in\xi(f_j)$.

All polymorphisms of $\Q$ are projections. To see this, for an $m$-ary
polymorphism $g$ let $a(U)=g(\one_U)$ for $U\subseteq[m]$.
The unary relations force $a(\varnothing)=0$ and $a([m])=1$.
Preserving the Boolean relation $x+y=z$ over the integers gives
$a(U\cup W)=a(U)+a(W)$ for disjoint $U,W$. Thus exactly one singleton
has value one and $g$ projects onto its index.

If $T$ fails to tile, associate to $f$ the projections indexed by $J(f)$.
By~\eqref{eq:lists} this gives a $(d,1)$-homomorphism. Conversely, if $T$
tiles, fix $d,r$ and take a symmetric $f$ of arity $m=(r+1)d$.
Let $I$ index the projections in $\xi(f)$. Choose a permutation $\sigma$
of $[m]$ for which $I,\sigma I,\ldots,\sigma^r I$ are pairwise disjoint,
by cycling $r+1$ disjoint copies of $I$. In the constant chain at $f$
with every map equal to $\sigma$, no two positions meet the required
condition. This proves part~\ref{itm:dr}, even with $r$ fixed to one.

\subsection{Local distributions and the quotient}

We use the local distribution formulation of Sherali--Adams
\cite[\S4]{DO}. An $\ell$-local solution of $\X$ over a structure is a
family of probability distributions $\mu_U$ on partial solutions for
all $U\subseteq X$ of size at most $\ell$, with the marginal on each
$W\subseteq U$ equal to $\mu_W$. Level $\ell$ accepts if such a family
exists. For $\ell$ at least the maximum arity this implies BLP feasibility
by taking the distributions on singletons and on constraint scopes.
A genuine solution provides a family of point masses at every level.

The transfer through the power construction must account for a quotient
element having representatives on many different sets of variables.

\begin{lemma}\label{lem:transfer}
Let $k\ge1$ and $\ell\ge6$. If $\X$ has a $k(\ell+1)$-local solution over
$\Q$, its image $\Y$ under the $k$-consistency reduction has an
$\ell$-local solution over $\A$.
\end{lemma}

\begin{proof}
For $|U|\le k$ the support of $\mu_U$ survives the consistency deletions.
Every positive-probability assignment restricts to one of positive
probability and extends with positive probability to each larger set of
size at most $k$, by equality of the marginals. Thus $\mu_U$ is
supported on $\mathcal F_U$.

For at most $\ell+1$ representatives $(U_i,a_i)$, put $W=\bigcup_i U_i$.
Sample $h$ from $\mu_W$ and assign the joint values
\begin{equation}\label{eq:sample}
                         a_i(h|_{U_i}).
\end{equation}
This uses at most $k(\ell+1)$ variables. The laws agree on subfamilies
by marginal consistency. A pair related by~\eqref{eq:identify} receives
equal values almost surely. Equality almost surely for pairs is
transitive here, since any three representatives have a common law.
Thus any two representatives of the same element receive equal
values almost surely in their pair law.

On at most $\ell$ positions we may therefore replace any one
representative by another of the same element without changing
the joint law. Indeed, sample both representatives together with
all other positions, using the extra slot in the bound $\ell+1$.
Choose one representative per quotient element. For a constraint of
$\Y$, replace the chosen representatives one at a time by a tuple
witnessing the constraint in a single copy. In that copy
\eqref{eq:sample} just evaluates the tuple at a common coordinate,
so the resulting values satisfy the strong relation. This also works
for repeated positions. The laws on the chosen representatives thus
give the required local solution.
\end{proof}

\subsection{An unsatisfiable instance with local distributions}

We give the elementary parity obstruction we need. It is a Tseitin
system on a toroidal grid. Georgiou and Magen \cite[Corollary 15]{GM} give a linear
Sherali--Adams rank lower bound for Tseitin systems on suitable expanders.

\begin{lemma}\label{lem:torus}
For every $b\ge1$ there is an instance $\X\noto\Q$ with a $b$-local
solution over $\Q$.
\end{lemma}

\begin{proof}
On the $n\times n$ toroidal grid with $n>2b+2$, put a Boolean variable
on every edge. At each vertex prescribe the parity of its four incident
edges, using one odd vertex and all others even. These are relations of
$\Q$. Summing all equations modulo two gives a contradiction, since
every edge occurs twice.

For each set $U$ of at most $b$ edges, the graph after deleting $U$
has a unique component $G_U$ containing more than half its vertices.
Indeed at least $n-b$ horizontal cycles and $n-b$ vertical cycles
are intact. They intersect across directions, and the horizontal
cycles alone cover more than half the vertices.

Choose $v\in G_U$, reverse its prescribed parity, and take the uniform
distribution on the global solutions of the modified system. Such
solutions exist since the modified parities sum to zero. For instance,
one can set all non-tree edges to zero and solve along a spanning tree
from the leaves to the root. Let $\mu_U$ be the marginal on $U$.
It is supported on partial solutions of the original instance since
$v$ has some incident edge outside $U$.

The marginal is independent of $v\in G_U$. Moving the reversed parity
to another vertex of that component amounts to flipping all bits on
a path disjoint from $U$, a bijection between the two sets of solutions
that preserves every bit in $U$. For $W\subseteq U$ we have
$G_U\subseteq G_W$ by the size condition. We may therefore reverse
the parity at the same vertex for both marginals. This proves consistency.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:criteria}]
If $T$ tiles, every level $\ell\ge6$ succeeds by Lemma~\ref{lem:round}.
Given any $k$, take an unsatisfiable instance from Lemma~\ref{lem:torus}
with $b=7k$. By Lemma~\ref{lem:transfer} its image has a $6$-local
solution over $\A$ and hence maps to $\B_T$. Thus this $k$ fails to give
a reduction.

If $T$ fails to tile, Proposition~\ref{prop:reduction} gives a correct
reduction for some fixed $k$. For every $\ell\ge6$ repeat the construction
with $b=k(\ell+1)$. Now the image has an $\ell$-local solution over
$\A$ but does not map to $\B_T$, by soundness of the reduction.
Hence every such level fails, as do weaker levels by restriction.
Together with the chain argument this proves all three equivalences.
Berger's theorem gives undecidability.
\end{proof}

\end{document}